\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,mathrsfs}
\usepackage{xcolor,microtype,hyperref,fancyhdr,enumitem}
\hypersetup{colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,
 urlcolor=blue!40!black,pdftitle={A two-thirds-power deficit for complete arcs},
 pdfauthor={}}
\setlist{nosep,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbf F}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\pa}{p_a}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\title{Complete planar arcs over nonsquare binary fields}
\author{Jos\'e Felipe Voloch}
\address{School of Mathematics and Statistics, University of Canterbury, Christchurch 8140, New Zealand}
\email{felipe.voloch@canterbury.ac.nz}
\urladdr{https://www.math.canterbury.ac.nz/~f.voloch/}

\begin{document}
\maketitle\thispagestyle{plain}

\begin{abstract}
Let $m'_2(q)$ be the largest size of a complete arc in $\operatorname{PG}(2,q)$
other than a hyperoval. We prove
\[
 m'_2(q)\le q-\floor{q^{2/3}-q^{1/3}}
 \qquad(q=2^h\ge512,\ h\text{ odd}).
\]
The geometric statement underlying the proof is a degree obstruction for
arbitrary geometrically irreducible Frobenius nonclassical plane curves;
an origin from an arc is unnecessary. The argument uses the curve and a
Frobenius twist of its dual, exact weighted point counts, and a local
conductor inequality that allows arbitrary singularities. We give a sharper
bound obtained by optimizing over powers of two, determine its leading
constant according to $h\bmod3$, and prove further refinements using a
characteristic-two normal form. Exact finite computations give, for example,
$m'_2(128)\le105$, $m'_2(512)\le452$, and $m'_2(2048)\le1875$.
\end{abstract}

\section{Introduction}

\subsection{AI use}
\label{ai}

Apart from this subsection (and the first paragraph in the next one), this paper is AI generated. 
I had some notes making the modest improvement of my old bound $m'_2(q)\le q -\sqrt{2q}+2$ to $m'_2(q)\le q -\sqrt{2q}$, (for $q$ even and nonsquare) following the same strategy as the old result,
which I uploaded to ChatGPT 5.6 to check the proof and suggest possible improvements. After some back and forth, ChatGPT generated the argument below using the dual curve, substantially improving the bound. I also had Claude Opus 5 run an audit of the manuscript and included corrections from the output of this audit. 

\subsection{Statements and conventions}

Throughout $PG(2,q)$ denotes the projective plane over the finite field of $q$ elements. 
An arc is a set of points in $PG(2,q)$ with no three collinear; it is complete if it
cannot be enlarged. The quantity $m'_2(q)$ is defined to be the largest cardinality of a complete arc other
than the $(q+2)$-arcs, or hyperovals. Segre's classical bound is $m'_2(q)\le q -\sqrt{q}+1$, $q$ even which is
tight when $q$ is a square (see, e.g. \cite{BL18} for the full historical development). I improved it to $m'_2(q)\le q -\sqrt{2q}+2$ in \cite{V91} for $q$ nonsquare that had seen no improvement until the present work.

Write
\begin{equation}\label{eq:kt}
 k=q+2-t
\end{equation}
for the size of an arc. Thus an upper bound on $k$ is a lower bound on $t$.

All plane curves in the geometric assertions are geometrically irreducible.
Their genus and their number $N$ of rational points refer to the smooth
projective normalization. We separately write $M_{\rm sm}$ for the number
of smooth rational points on a plane model. A plane curve is
$q$-Frobenius nonclassical if the tangent at a general point $P$ contains
$\Fr_q(P)$; its nontrivial Frobenius order then equals its generic tangent
contact order. In characteristic two this order is a power of two.

\begin{theorem}\label{thm:main}
Suppose $q=2^h\ge512$ and $h$ is odd. Then
\begin{equation}\label{eq:main}
 \boxed{m'_2(q)\le q-\floor{q^{2/3}-q^{1/3}}.}
\end{equation}
More precisely, put
\begin{align}
 A_\nu(q)&=\frac{q+3\nu+2}{\nu+2},\label{eq:A}\\
 B_\nu(q)&=\frac{1-\nu+\sqrt{(\nu-1)^2+4\nu(q+2)}}2,\label{eq:B}\\
 T(q)&=\min_{\substack{\nu=2^e\\1\le e<h}}
   \max\{\ceil{A_\nu(q)},\ceil{B_\nu(q)}\}.\label{eq:T}
\end{align}
Then
\begin{equation}\label{eq:optimized}
 \boxed{m'_2(q)\le q+2-T(q).}
\end{equation}
\end{theorem}

\begin{theorem}\label{thm:curve}
Under the same assumptions on $q$, every $q$-Frobenius nonclassical
nonlinear plane curve defined over $\F_q$ has degree
\begin{equation}\label{eq:curvebound}
 d\ge T(q),\qquad
 d>q^{2/3}-q^{1/3}+1.
\end{equation}
If $d\le q/8$ and $\nu$ is its Frobenius order, then the more informative
necessary conditions are
\begin{equation}\label{eq:scalar}
 \boxed{(\nu+2)d\ge q+3\nu+2,\qquad
        d(d+\nu-1)\ge\nu(q+2).}
\end{equation}
\end{theorem}

The curve theorem is useful because it isolates the main geometric work.
The passage to arcs uses only the envelope construction and the
St\"ohr--Voloch bound. No assumption of ordinary singularities, rational
tangent directions at singular points, or irreducibility of the entire
envelope is made.

\begin{corollary}\label{cor:asymptotic}
As $h$ tends to infinity through odd integers,
\begin{equation}\label{eq:asymptotic}
 m'_2(2^h)\le 2^h-c_h2^{2h/3}+O(2^{h/3}),
\end{equation}
where
\[
 c_h=\begin{cases}
  1,&h\equiv0\pmod3,\\
  2^{1/3},&h\equiv1\pmod3,\\
  2^{1/6},&h\equiv2\pmod3.
 \end{cases}
\]
\end{corollary}

Section~\ref{sec:refine} proves the additional exact bound
\begin{equation}\label{eq:cubeintro}
 \boxed{m'_2(u^3)\le u^3-u^2+\frac u2,
        \qquad u=2^{2r+1}\ge8.}
\end{equation}
Section~\ref{sec:numerical} records finite bounds, including $q=32,128$,
where the convenient restriction $t\le q/8$ does not cover the critical range.
The comparison with $q-\sqrt{2q}$ in that section refers to the 
bound that started this investigation. The classical nonsquare bound is
$q-\sqrt{2q}+2$ from \cite{V91}, see subsection \ref{ai}.

\section{From a complete arc to a curve}\label{sec:envelope}

\begin{lemma}\label{lem:envelope}
Let $q$ be even and let $\mathcal A$ be a complete $k$-arc other than a
hyperoval, with $k=q+2-t$ and $k>t+2$. Its Segre envelope has degree $t$.
Every geometric irreducible component $C$ is defined over $\F_q$, has
degree $2\le d\le t$, and contains at least $kd$ distinct smooth
$\F_q$-points. In particular, $N\ge kd$ on its normalization.
\end{lemma}

\begin{proof}
Use Segre's envelope theorem in the form of \cite[Theorem 11]{BL18}.
For each $a\in\mathcal A$, let $L_a$ be its line in the dual plane.
The restriction of the degree-$t$ envelope polynomial to $L_a$ has exactly
$t$ distinct zeros, the points representing the unisecants through $a$.
All these zeros are rational, and all intersections are simple.

Consequently the envelope is reduced, and each intersection with any
$L_a$ is smooth on the entire envelope. A geometric component of degree
$d$ meets each $L_a$ in $d$ such points. The resulting $kd$ points are
distinct: a unisecant cannot pass through two points of the arc.
At any one of these rational smooth points there is a unique geometric
component, so Frobenius fixes that component. It is therefore defined
over $\F_q$.

A line component would correspond to a rational point $R$ in the
original plane such that every line $Ra$, $a\in\mathcal A$, is a
unisecant. The point $R$ cannot belong to the arc, since an $L_a$ is not
an envelope component. Thus $R$ could be added to the arc, contradicting
completeness. Hence $d\ge2$.
\end{proof}

Let $\lambda$ be the nontrivial Frobenius order of the line series on
$C$, using $\lambda=1$ in the Frobenius classical case. St\"ohr--Voloch
\cite{SV86}, together with $2g-2\le d(d-3)$, gives
\begin{equation}\label{eq:SV}
 N\le\frac{\lambda(2g-2)+(q+2)d}{2}
   \le\frac{d\{\lambda(d-3)+q+2\}}2.
\end{equation}
The normalization convention in this formula is also stated explicitly
in \cite[Theorem 1.1]{BH17}. For an envelope component, therefore,
\begin{equation}\label{eq:arcSV}
 \lambda(d-3)\ge q+2-2t.
\end{equation}
If $3t<q+5$, the value $\lambda=1$ is impossible, because $d\le t$.
Thus every component is Frobenius nonclassical in this range.
In particular, this applies when $t\le q/8$.

\section{A curve and a Frobenius twist of its dual}\label{sec:duality}

Let $q$ be a power of two and let $C/\F_q$ be a nonlinear Frobenius nonclassical plane curve of degree
$d$, and let $\nu$ be its generic tangent contact order. In this section
assume $\nu<q$, and write
\begin{equation}\label{eq:mu}
 \mu=q/\nu.
\end{equation}
In the applications $d\le q/8$, so this assumption is automatic:
a generic tangent contains the two distinct points $P$ and $P^{(q)}$,
and hence $\nu+1\le d$.

We use two standard Gauss-map facts. The generic contact theorem identifies
the inseparable Gauss degree with $\nu$ \cite[Theorem 2.1]{H89}.
For a Frobenius nonclassical plane curve the Gauss map is purely
inseparable \cite{HV90}; see also \cite[Theorem 1.1]{A21}.

\begin{lemma}\label{lem:rootdual}
There is a geometrically irreducible plane curve $C^\dagger/\F_q$ of
degree $D$, where $D$ is the degree of the ordinary dual of $C$, with
the following properties:
\begin{enumerate}
\item $C$ and $C^\dagger$ have isomorphic function fields over $\F_q$,
and thus have the same genus and the same normalization point count $N$;
\item $C^\dagger$ is $q$-Frobenius nonclassical of order $\mu=q/\nu$;
\item the ordinary dual of $C^\dagger$ has degree $d$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose affine coordinates with $x$ separating and put
$K=\F_q(C)=\F_q(x,y)$. The two Gauss-map facts imply that its Gauss
field is $K^\nu$. Thus its tangent coefficients can be written using
$a,b\in K$ as
\begin{equation}\label{eq:tangentroots}
 y=a^\nu+xb^\nu,\qquad \F_q(a,b)=K,
\end{equation}
So, $y^\mu=a^q+x^\mu b^q$. Frobenius nonclassicality gives $y^q=a^\nu+x^qb^\nu$, so
\begin{equation}\label{eq:rootFrob}
 y^\mu=a+x^\mu b,
 \qquad a^q+a=x^\mu(b^q+b).
\end{equation}
Let $C^\dagger$ be the plane model parametrized by the coordinates
$(b,a)$. Its function field is $K$ over $\F_q$. The ordinary dual of
$C$ has coordinates $(b^\nu,a^\nu)$, so $C^\dagger$ is obtained by
applying the inverse coefficient Frobenius to that dual equation;
in particular its degree is $D$ and it is defined over $\F_q$.

Differentiating the second identity in \eqref{eq:rootFrob} and, using that $\nu < q$, so $mu > 1$ and $d(x^{\mu})=0$, gives
$da=x^\mu db$. Here $db\ne0$, since otherwise $da=db=0$ would
contradict $K=\F_q(a,b)$. In coordinates $(B,A)$ on $C^\dagger$, the
tangent line at $(b,a)$ is
\[
 A+x^\mu B+y^\mu=0.
\]
Its Gauss field is $\F_q(x^\mu,y^\mu)=K^\mu$, and its image is a
coefficient Frobenius twist of $C$. The tangent therefore has generic
contact order $\mu$, and its image has degree $d$.
The second identity of \eqref{eq:rootFrob} says precisely that
$(b^q,a^q)$ lies on this tangent, proving Frobenius nonclassicality.
\end{proof}

It is the curve $C^\dagger$, with its $\F_q$-isomorphic function field,
that is used below. This avoids identifying the original curve with the
normalization of its ordinary dual without accounting for the twist.

\begin{lemma}[Weighted point identity]\label{lem:weighted}
With the preceding notation,
\begin{equation}\label{eq:weighted}
 \sum_{P\in C(\F_q)_{\rm plane}}\mult_P(C)
   =(q+1)d-\nu D.
\end{equation}
Consequently
\begin{equation}\label{eq:upperN}
 \boxed{N\le(q+1)d-\nu D,\qquad
        N\le(q+1)D-\mu d.}
\end{equation}
\end{lemma}

\begin{proof}
On the normalization, the sections
$X_iX_j^q-X_jX_i^q$ have total degree $(q+1)d$. After removal of
their common divisor they define the Gauss map: generically the line
joining $P$ and $P^{(q)}$ is the tangent at $P$.
The resulting base-point-free system has degree $\nu D$.

Their common zeros are exactly the branches centered at rational plane
points. At such a center take rational affine coordinates $(u,v)$
vanishing there. The minimum valuation of the cross-product sections
is the minimum of the valuations of $u^q-u$ and $v^q-v$, namely
$m_\beta=\min\{\ord_\beta u,\ord_\beta v\}$.
Summing over the branches at $P$ gives $\mult_P(C)$, proving
\eqref{eq:weighted}. A rational point of the normalization contributes
at least one to this weighted sum; nonrational branches at rational
centers only increase the sum. Hence the first inequality in
\eqref{eq:upperN}; apply the same argument to $C^\dagger$ for the second.
\end{proof}

\section{The conductor and two symmetric degree inequalities}\label{sec:local}

Work over an algebraic closure for local computations. If $C:F=0$ is Frobenius non-classical of 
degree $d$, let $B$ be the common base divisor of its first partial
derivatives on the normalization, and set
\[
 E=\deg B,\qquad
 \Delta=\pa(C)-g,\qquad \pa(C)=\frac{(d-1)(d-2)}2.
\]
At each geometric branch $\beta$, choose an affine chart, a uniformizer
$z$, and a generic separating linear coordinate $x$, and put
\[
 \rho_\beta=\ord_z(dx/dz)
   =\min\{\ord_z(dx/dz),\ord_z(dy/dz)\},\qquad
 R=\sum_\beta\rho_\beta.
\]
The plane conductor/different identity is
\begin{equation}\label{eq:conductor}
 E=2\Delta+R.
\end{equation}
Locally, if $c_\beta$ is the conductor exponent, it says that the polar
base valuation is $c_\beta+\rho_\beta$, and $\sum c_\beta=2\Delta$.
For an individual branch, choose a separating coordinate \(x\), and let \(f(x,Y)\in k[[x]][Y]\) be the monic distinguished polynomial defining its completed local ring, obtained by formal Weierstrass preparation. Then 
$\ord(f_y)=2\delta_\beta+\ord(dx/dz)$; intersections with the other
branches supply the remaining conductor contributions. These are identities
of differents and conductors, valid also for wild projections. See
\cite[Theorem 1.3 and Section 3]{NU} for the arbitrary-characteristic
conductor/Jacobian formulation.

(Suggested correction from Claude:
Theorem 1.3 of \cite{NU} is ``$X$ is a local complete intersection iff $\widehat{\mathscr{I}}(\mathscr{O}_X)=\mathfrak{C}_X$'' , an lci characterization, not a conductor/Jacobian formula. What this section needs is $\operatorname{Jac}X\cdot\mathcal{O}{X'}=\mathfrak{C}_X\cdot\operatorname{Jac}(X'/X)$, which appears there only as the intermediate equality (3.8.1). Citing the theorem as stated implies you need the hard direction; you need the trivial one (a plane curve is a hypersurface, hence lci), and \cite{NU} dispatch that direction in one line, by appeal to Remark 2.6(1) with the parenthetical "which is still true in our case" plus Lemma 3.11. An alternative reference is \cite{K}.)

The polar system and \eqref{eq:conductor} give
\begin{equation}\label{eq:class}
 \nu D=d(d-1)-E=2g-2+2d-R.
\end{equation}
Use $E^\dagger,R^\dagger,\Delta^\dagger$ for $C^\dagger$; then
\begin{equation}\label{eq:dualclass}
 \mu d=D(D-1)-E^\dagger=2g-2+2D-R^\dagger.
\end{equation}
In particular,
\begin{equation}\label{eq:polar}
 \nu D\le d(d-1),\qquad \mu d\le D(D-1).
\end{equation}

\begin{lemma}[Local genus loss]\label{lem:local}
Every individual geometric branch satisfies
\[
 2\delta_\beta\ge(\nu-1)\rho_\beta.
\]
Consequently
\begin{equation}\label{eq:local}
 (\nu-1)R\le2\Delta.
\end{equation}
This includes $\nu=2$.
\end{lemma}

\begin{proof}
The inseparability of the Gauss map gives, locally,
$y=A(z)^\nu+xB(z)^\nu$. By the choice of $x$,
$B^\nu=y'/x'$ is regular, and then $A$ is regular as well. Center $x,y$
at the branch point. For every nonidentity embedding $\sigma$ of the
separable extension $\overline{\F}_q((z))/\overline{\F}_q((x))$ into
its normal closure,
\[
 y-\sigma y=(A-\sigma A)^\nu+x(B-\sigma B)^\nu.
\]
Differences of regular power series are divisible by $z-\sigma z$ in
the integral closure. Thus
\[
 v(y-\sigma y)\ge\nu\,v(z-\sigma z).
\]
Sum over the embeddings, with the valuation normalized by $v(z)=1$.
The product of the conjugate differences of $y$ is $f_y$, up to a unit,
for a Weierstrass equation of the branch. The corresponding product for
$z$ generates the different of $\overline{\F}_q[[z]]$ over
$\overline{\F}_q[[x]]$, of valuation $\rho_\beta$. These rings are
monogenic for this purpose by Weierstrass preparation. Therefore
\[
 2\delta_\beta+\rho_\beta=v(f_y)\ge\nu\rho_\beta.
\]
Finally $\sum_\beta\delta_\beta\le\Delta$, since intersections of
distinct branches make additional nonnegative contributions to $\Delta$.
\end{proof}

\begin{proposition}\label{prop:symmetric}
The degrees of $C$ and $C^\dagger$ satisfy
\begin{align}
 d(q+2\nu+1-d)&\le\nu(\nu+1)D,\label{eq:localC}\\
 D(q+2\mu+1-D)&\le\mu(\mu+1)d.\label{eq:localD}
\end{align}
\end{proposition}

\begin{proof}
Substitute $R=2g-2+2d-\nu D$ into \eqref{eq:local}. Rearrangement gives
\[
 \nu(2g-2)\le d(d-2\nu-1)+\nu(\nu-1)D.
\]
By $R^\dagger\ge0$ and \eqref{eq:dualclass},
\[
 \nu(2g-2)\ge qd-2\nu D.
\]
Combining proves \eqref{eq:localC}; interchange the two curves for
\eqref{eq:localD}.
\end{proof}

\begin{lemma}[Smooth rational points]\label{lem:lower}
For $C$,
\begin{equation}\label{eq:lower}
 N\ge M_{\rm sm}\ge d(q-d+2).
\end{equation}
The same statement holds for $C^\dagger$, with $D$ in place of $d$.
\end{lemma}

\begin{proof}
The weighted point identity and the polar degree formula give the exact
identity
\begin{align*}
 M_{\rm sm}
 &= (q+1)d-\nu D
       -\sum_{P\in\Sing(C)(\F_q)}\mult_P(C)\\
 &= d(q-d+2)+2\Delta+R
       -\sum_{P\in\Sing(C)(\F_q)}\mult_P(C).
\end{align*}
At every singular point of multiplicity $m\ge2$,
$2\delta_P\ge m(m-1)\ge m$. Thus the correction is nonnegative.
Every smooth rational plane point lifts to a rational normalization point.
\end{proof}

The lower bound is the one supplied by Borges--Homma
\cite[Theorem 1.3]{BH17}; the proof above records it directly from the
identities already needed here. The distinction between smooth plane
points, weighted plane points, and normalization points is essential.

Combining \eqref{eq:SV} with \eqref{eq:lower} gives
\begin{equation}\label{eq:scalarfirst}
 \nu(d-3)\ge q+2-2d,
 \quad\text{equivalently}\quad
 (\nu+2)d\ge q+3\nu+2.
\end{equation}
Applying \eqref{eq:lower} to $C^\dagger$ and \eqref{eq:upperN} to $C$
also gives
\begin{equation}\label{eq:H}
 H(D)\le0,\qquad
 H(X)=X(q+\nu+2-X)-(q+1)d.
\end{equation}

\section{The large dual and the second scalar inequality}\label{sec:large}

\begin{lemma}[Large dual]\label{lem:large}
Let $q=2^h$ with $h$ odd. If $C$ is Frobenius nonclassical and
$d\le q/8$, then
\begin{equation}\label{eq:large}
 \boxed{D>q+\nu+2-2d.}
\end{equation}
\end{lemma}

\begin{proof}
We have
\[
 H(2d)=d(q+2\nu+3-4d)>0.
\]
The quadratic $H$ is symmetric about $(q+\nu+2)/2$, so
\eqref{eq:H} implies
\begin{equation}\label{eq:twoalternatives}
 D<2d\quad\text{or}\quad D>q+\nu+2-2d.
\end{equation}
Suppose $D<2d$, and set $r=D/d$. From the lower bound for $C$ and
the upper bound for $C^\dagger$,
\[
 r\ge\frac{q-d+2+\mu}{q+1}>\frac78.
\]
Since $D<2d\le q/4$, \eqref{eq:H} gives
\[
 r\le\frac{q+1}{q+\nu+2-D}<\frac43.
\]

Because $\nu\mu=q=2^h$ and $h$ is odd, at least one of
$\nu^2\le q/2$ and $\mu^2\le q/2$ holds. If $\nu^2\le q/2$,
then \eqref{eq:localC} implies
\[
 q+1-d\le r\nu^2+(r-2)\nu<\frac{2q}{3},
\]
whereas $q+1-d\ge7q/8+1$. If $\mu^2\le q/2$, then
\eqref{eq:localD} implies
\[
 r(q+1-D)\le\mu^2+(1-2r)\mu\le\frac q2.
\]
But its left side is greater than $(7/8)(3q/4)=21q/32$.
Both alternatives are impossible. This excludes the first case of
\eqref{eq:twoalternatives}.
\end{proof}

This is precisely where the nonsquare hypothesis enters. For square
$q$, the balanced case $\nu=\mu=\sqrt q$ is available, and the preceding
dichotomy fails.

\begin{proposition}\label{prop:secondscalar}
Under the hypotheses of Lemma~\ref{lem:large},
\begin{equation}\label{eq:secondscalar}
 \boxed{d(d+\nu-1)\ge\nu(q+2).}
\end{equation}
\end{proposition}

\begin{proof}
Set $U=d(d-1)/\nu$. By \eqref{eq:polar}, $U\ge D$.
Lemma~\ref{lem:large} puts $D$ strictly to the right of the vertex of
$H$, since $d\le q/8$. The quadratic is decreasing there, so
$H(U)\le H(D)\le0$. Direct factorization gives
\begin{equation}\label{eq:factor}
 H(U)=\frac{d(d-1-\nu)}{\nu^2}
       \bigl\{\nu(q+2)-d(d+\nu-1)\bigr\}.
\end{equation}
The first factor is positive. Indeed, a generic tangent gives
$d\ge\nu+1$; equality would imply $D\le U=d$, contradicting
Lemma~\ref{lem:large}. The expression in braces is therefore
nonpositive, as required.
\end{proof}

Equations \eqref{eq:scalarfirst} and \eqref{eq:secondscalar} prove
the scalar assertions in Theorem~\ref{thm:curve}. Their dominant terms
are $d\gtrsim q/\nu$ and $d\gtrsim\sqrt{q\nu}$.
Balancing them gives $\nu\asymp q^{1/3}$ and $d\asymp q^{2/3}$.

\section{Uniform bound, optimization, and the arc conclusion}\label{sec:optimization}

\subsection{Eliminating the Frobenius order}
\label{frob}
Assume $d\le q/8$. The two scalar inequalities give
\[
 \frac{q+2-2d}{d-3}\le\nu
   \le\frac{d(d-1)}{q+2-d}.
\]
The denominators are positive: \eqref{eq:scalarfirst} forces $d>3$.
Multiplication and simplification yield
\begin{equation}\label{eq:cubic}
 P_q(d):=d^3-6d^2+3(q+3)d-(q+2)^2\ge0.
\end{equation}
For real $x$,
\[
 P'_q(x)=3\bigl((x-2)^2+q-1\bigr)>0.
\]
Put $Q=q^{1/3}$. An exact substitution gives
\begin{equation}\label{eq:cubiceval}
 P_q(Q^2-Q+1)=-Q^2(3Q^2-4Q+3)<0.
\end{equation}
Thus
\begin{equation}\label{eq:strictd}
 d>Q^2-Q+1.
\end{equation}
For $q\ge512$, we have $Q\ge8$ and
$q/8\ge Q^2>Q^2-Q+1$. Therefore \eqref{eq:strictd} also holds
automatically if $d>q/8$. This proves the uniform curve bound globally.

\subsection{The exact optimization over powers of two}

For a fixed $\nu$, the two scalar inequalities are exactly
$d\ge A_\nu(q)$ and $d\ge B_\nu(q)$. Taking ceilings and minimizing
gives $d\ge T(q)$ whenever $d\le q/8$.
To extend this conclusion to every $d$, observe that
\begin{equation}\label{eq:Tsmall}
 T(q)\le q/8\qquad(q\ge512).
\end{equation}
Indeed, choose $\nu=8$ and $d=q/8$. The first scalar inequality is
$q/4\ge26$. The second, after multiplication by $64$, is
$q^2-456q-1024\ge0$, which holds for $q\ge512$.
Here $q/8$ is an integer. The conclusion is then immediate also for
$d>q/8$. This completes Theorem~\ref{thm:curve}.

\subsection{Deduction for complete arcs}

Let $\mathcal A$ be a complete arc other than a hyperoval, and put
$t=q+2-|\mathcal A|$. If $t>q/8$, then both conclusions of
Theorem~\ref{thm:main} follow from \eqref{eq:Tsmall} and
$q/8>Q^2-Q+1$. If $t\le q/8$, Lemma~\ref{lem:envelope} applies,
and \eqref{eq:arcSV} excludes Frobenius classical components.
Choose any component. It is Frobenius nonclassical and $d\le t$,
so Theorem~\ref{thm:curve} gives
\[
 t\ge T(q),\qquad t>Q^2-Q+1.
\]
Since $t$ is an integer, the second inequality is
$t\ge\floor{Q^2-Q}+2$. Substitution into $k=q+2-t$ proves
\eqref{eq:main} and \eqref{eq:optimized}.

\subsection{Leading constants}

An adjacent power of two gives $T(q)=O(Q^2)$, where $Q=q^{1/3}$.
The two scalar inequalities then force every minimizing $\nu$ to be
bounded above and below by fixed positive multiples of $Q$; this follows
from the two displayed bounds on $\nu$ at the beginning of subsection \ref{frob}.
Uniformly for such $\nu$,
\[
 \max\{A_\nu(q),B_\nu(q)\}
  =\max\{q/\nu,\sqrt{q\nu}\}+O(Q).
\]
The expression on the right decreases up to $\nu=Q$ and increases
afterward. Thus its minimum on the powers of two is attained at a power
adjacent to $Q$. Powers outside these adjacent choices cannot lower the
leading term. Write $h=3a+j$.
\[
\begin{array}{c|c|c}
 j&\text{relevant values of }\nu&
 \min\max\{q/\nu,\sqrt{q\nu}\}/q^{2/3}\\\hline
 0&2^a&1\\
 1&2^a,\ 2^{a+1}&2^{1/3}\\
 2&2^{a+1}&2^{1/6}
\end{array}
\]
This proves Corollary~\ref{cor:asymptotic}. The two values in the
middle row tie at leading order; retaining the exact formulas resolves
the rounding and lower-order terms.

\section{Normal forms and sharper exact families}\label{sec:refine}

The following criterion is independent of finite-field Frobenius
nonclassicality. It sharpens the sufficient condition $E<d/2$ in the
characteristic-two argument of Hefez
\cite[Theorem 5.11, equation (5.14), and Corollary 5.16]{H89}.

\begin{lemma}\label{lem:normal}
Let $C:F=0$ be a geometrically irreducible plane curve in characteristic
two with generic tangent contact $\nu=2^e\ge4$. If $E<d$, then
\begin{equation}\label{eq:normal}
 F=\sum_{i=0}^2X_iP_i^\nu,\qquad d\equiv1\pmod\nu.
\end{equation}
Over a perfect field the $P_i$ have coefficients in the field of
definition of $F$.
\end{lemma}

\begin{proof}
Put $F_i=\partial_iF$, $F_{ij}=\partial_i\partial_jF$, and
$H_i=D_i^{(2)}F$, using Hasse derivatives. The quadratic coefficient
on a generic tangent vanishes. The tangent direction with coordinates
$F_j,F_i$ in positions $i,j$ therefore gives, on $C$,
\begin{equation}\label{eq:Hasse2}
 F_j^2H_i+F_i^2H_j=F_iF_jF_{ij}.
\end{equation}
At a branch choose $j$ with $\ord(F_j)=b_\beta$, the polar base
valuation, and put $a=\ord(F_i)\ge b_\beta$. In local line-bundle
trivializations all polynomial sections are regular, so
\[
 2b_\beta+\ord H_i
 \ge\min\{2a+\ord H_j,\ a+b_\beta+\ord F_{ij}\}
 \ge a+b_\beta.
\]
Hence
\[
 \ord_\beta H_i\ge\ord_\beta F_i-b_\beta.
\]
If $H_i\ne0$, then $F_i\ne0$: otherwise \eqref{eq:Hasse2} and
$\deg H_i<d$ force $H_i=0$. Summing the valuation inequality and using
B\'ezout gives $d(d-2)\ge d(d-1)-E$, contrary to $E<d$.
Thus all $H_i=0$. Equation \eqref{eq:Hasse2} also forces all mixed
$F_{ij}=0$; cases with $F_i=0$ are automatic. Differentiated Euler
then gives $(d-1)F_i=0$, so $d$ is odd. The $F_i$ are squares, and
Euler gives $F=\sum X_iQ_i^2$.

Suppose inductively $F=\sum X_iQ_i^r$ for a power of two
$2\le r<\nu$. The tangent coefficient of degree $r$ vanishes, giving
\[
 F_j^rD_i^{(r)}F=F_i^rD_j^{(r)}F\quad\text{on }C.
\]
If $D_i^{(r)}F\ne0$, valuation and B\'ezout yield
\[
 d(d-r)\ge r\{d(d-1)-E\},
 \quad\text{hence}\quad E\ge(1-1/r)d^2\ge d,
\]
a contradiction. Thus all $D_i^{(r)}F=0$. In the existing normal
form this says $\sum X_j(\partial_iQ_j)^r=0$; the three monomial
residue classes modulo $r$ are distinct, so every $\partial_iQ_j=0$.
Each $Q_j$ is a square and the exponent upgrades to $2r$. Induction
reaches $\nu$. Finally $P_i^\nu=F_i$, so perfectness gives the
assertion about coefficients.
\end{proof}

\begin{remark}\label{rem:normaldegree}
In addition, if $C/\F_q$ is Frobenius nonclassical, $\nu<q$,
$d\le q$, and the lemma applies, then
\begin{equation}\label{eq:normaldegree}
 (\nu-1)d\le q-1.
\end{equation}
Indeed, putting $a=(d-1)/\nu$ and $\mu=q/\nu$, Frobenius
nonclassicality implies
$F\mid\sum X_i^\mu P_i$. The latter polynomial is nonzero because
$a<\mu$, so its three groups of monomials have disjoint supports.
Comparing degrees gives $d\le\mu+a$, which is \eqref{eq:normaldegree}.
\end{remark}

\subsection{Cubic field sizes}

\begin{theorem}\label{thm:cubes}
Let $q=u^3$, where $u=2^{2r+1}\ge8$. Every nonlinear
$q$-Frobenius nonclassical plane curve defined over $\F_q$ has
\[
 d\ge u^2-u/2+2.
\]
Consequently $m'_2(q)\le q-u^2+u/2$.
\end{theorem}

\begin{proof}
Suppose $d\le d_1=u^2-u/2+1$. Then $d\le q/8$ and
Lemma~\ref{lem:large} gives $D>q-2d$. If $\nu\le u/2$, then
\[
 (\nu+2)d<(u/2+2)u^2\le3u^3/4<q,
\]
contradicting \eqref{eq:scalarfirst}. If $\nu\ge2u$, then
\[
 \nu D>2u(q-2d)\ge\tfrac32u^4>d^2,
\]
contradicting \eqref{eq:polar}. Hence $\nu=u$.

The second scalar inequality excludes $d\le u^2-u/2$, since at
$d_0=u^2-u/2$ its left side is
\[
 d_0(d_0+u-1)=u^4-\tfrac54u^2+\tfrac12u<u(q+2).
\]
Thus $d=d_1$. Put $L=q-d+1$. It is to the right of the vertex of
$H$, and
\[
 H(L)=u^3-\tfrac{11}{4}u^2+\tfrac32u-1>0.
\]
Since $D$ is also on the decreasing side and $H(D)\le0$, it follows
that $D>L$, hence $D\ge q-d+2$. Consequently
\[
 E=d(d-1)-uD\le\tfrac34u^2-\tfrac32u<d.
\]
Lemma~\ref{lem:normal} forces $d\equiv1\pmod u$, but
$d=u^2-u/2+1\not\equiv1\pmod u$. This contradiction proves the
degree bound. The arc deduction follows as in
Section~\ref{sec:optimization}, since $d_1\le q/8$.
\end{proof}

\subsection{Twice a cube}

\begin{theorem}\label{thm:twicecube}
Let $q=2u^3$, where $u=4^m\ge16$, and put
\[
 T_u=2u^2-4u+11-\floor{\frac{20}{u+2}}.
\]
Every nonlinear $q$-Frobenius nonclassical plane curve defined over
$\F_q$ has $d\ge T_u+1$.
Consequently
\begin{equation}\label{eq:twicecube}
 m'_2(q)\le q+1-T_u.
\end{equation}
For $u\ge64$ this is $m'_2(q)\le q-2u^2+4u-10$.
\end{theorem}

\begin{proof}
Suppose $d\le T_u$. Polynomial division shows that
\[
 T_u=\ceil{\frac{2u^3+3u+2}{u+2}}
     \le2u^2-2u\le q/8.
\]
If $\nu\le u/2$, then
$(\nu+2)d\le(u/2+2)(2u^2-2u)<2u^3$, contradicting the first
scalar inequality. If $\nu\ge2u$, the inequalities $D>q-2d$
and $\nu D\le d(d-1)<d^2$ would imply
\[
 d^2+4ud>4u^4.
\]
For $d\le2u^2-2u$ the left side is at most $4u^4-4u^2$.
Therefore $\nu=u$, and the first scalar inequality forces $d=T_u$.

Let $\sigma=(u+2)d-(q+3u+2)$. It equals $2$ when $u=16$ and
$20$ when $u\ge64$, so $\sigma<u$. By \eqref{eq:localC},
\[
 E=d(d-1)-uD
  \le\frac{d\{(u+2)d-q-3u-2\}}{u+1}
  =\frac{d\sigma}{u+1}<d.
\]
But $d\equiv10\pmod u$ for $u=16$, and $d\equiv11\pmod u$
for $u\ge64$, contradicting Lemma~\ref{lem:normal}. The arc
conclusion again follows from the envelope argument.
\end{proof}

\section{Exact finite bounds and reproducibility}\label{sec:numerical}

The table compares the earlier estimate with the consequences of the
degree and point inequalities, first without and then with the
normal-form criterion. All entries are upper bounds; they are not
assertions that an arc or a curve with the limiting parameters exists.

\begin{center}
\begin{tabular}{r r r r}
\toprule
$q$&Earlier $q-\sqrt{2q}$&Duality inequalities&With normal form\\
\midrule
32&24&24&24\\
128&112&106&105\\
512&480&453&452\\
2048&1984&1876&1875\\
8192&8064&7736&7735\\
32768&32512&31761&31760\\
131072&130560&128208&128208\\
524288&523264&516343&516342\\
\bottomrule
\end{tabular}
\end{center}

For $q\ge512$ the middle column is exactly $q+2-T(q)$. The small
fields $32,128$ are handled by the full inequalities below, without
assuming $t\le q/8$.

\subsection{The finite necessary conditions}

Fix $q$ and $t$, with $3t<q+5$, $t<q/2$, and $k=q+2-t$.
A complete arc with this $t$ must supply integers $d,D$ and a power
of two $\nu$, with $\mu=q/\nu$, satisfying
\begin{align}
 &2\le\nu<q,\quad \nu+1\le d\le t,\quad D\ge\mu+1,
       \label{eq:finite1}\\
 &\nu(d-3)\ge q+2-2t,\label{eq:finite2}\\
 &\nu D\le d(d-1),\qquad \mu d\le D(D-1),\label{eq:finite3}\\
 &d(q+2\nu+1-d)\le\nu(\nu+1)D,\label{eq:finite4}\\
 &D(q+2\mu+1-D)\le\mu(\mu+1)d,\label{eq:finite5}\\
 &\max\{kd,\ d(q-d+2),\ D(q-D+2)\}\nonumber\\[-3pt]
 &\hspace{18mm}\le
      \min\{(q+1)d-\nu D,\ (q+1)D-\mu d\}.
      \label{eq:finite6}
\end{align}
These conditions require no chosen genus or assumed singularity type.
To obtain the last column, also exclude a tuple if $\nu\ge4$ and
\[
 E=d(d-1)-\nu D<d
\]
but either the congruence in Lemma~\ref{lem:normal} fails or
\eqref{eq:normaldegree} fails when $d\le q$. Apply the analogous
test to $C^\dagger$ using $\mu,D,E^\dagger$.

At the first threshold allowed by the unrefined conditions, the following
are the \emph{full} ranges of possible dual degrees in the cases that
gain one point. There is just one pair $(\nu,d)$ in each row.
\begin{center}
\begin{tabular}{r r r r r r}
\toprule
$q$&$t$&$\nu$&$d$&Possible $D$&Largest $E$\\
\midrule
128&24&4&24&136--138&8\\
512&61&8&61&453--457&36\\
2048&174&16&174&1876--1881&86\\
8192&458&16&458&13079--13081&42\\
32768&1009&32&1009&31761--31783&720\\
524288&7947&64&7947&986632--986669&2414\\
\bottomrule
\end{tabular}
\end{center}
In every row, $E<d$ and $d\not\equiv1\pmod\nu$, so the entire
threshold is excluded. For $q=131072$ the first allowed degree is
$d=2866$, with $\nu=64$, and the maximum possible $E$ is $5778$;
the normal-form argument does not exclude that threshold.

\subsection{What the computation establishes}

The accompanying script \texttt{verify\_arc\_bounds.py} uses exact integer
arithmetic. For each displayed $q$ it finds the first $t$ allowed by
\eqref{eq:finite1}--\eqref{eq:finite6}, with and without the normal-form
test. It verifies failure at $t-1$ and reports one tuple at $t$.
For fixed $q$ every condition relaxes as $t$ increases: the upper limit
on $d$ increases, $k$ decreases, and \eqref{eq:finite2} weakens.
The normal-form tests are independent of $t$. Thus failure at $t-1$
certifies failure at every smaller $t$.

The script also checks the exact scalar optimization for $q\ge512$
and the complete boundary ranges in the preceding table. It uses
$\lfloor\sqrt n\rfloor$ only, never floating-point square roots.
The retained tuple is a certificate that these necessary inequalities
do not force a still stronger bound; it is not an equation of a curve.

The main $q^{2/3}$ bound, its optimized version, and the exact families
in Section~\ref{sec:refine} have proofs independent of this computation.
The finite search is needed only for the remaining numerical refinements
and the two small fields.


\begin{thebibliography}{99}
\bibitem{A21}
N. Arakelian, \emph{Separable degree of the Gauss map and strict dual
curves over finite fields}, Bull. Braz. Math. Soc. (N.S.)
\textbf{52} (2021), 135--148.
\url{https://arxiv.org/pdf/1905.08882}.

\bibitem{BL18}
S. Ball and M. Lavrauw, \emph{Planar arcs}, J. Combin. Theory Ser. A
\textbf{160} (2018), 261--287. Theorem 11 in the linked version.
\url{https://arxiv.org/pdf/1705.10940}.

\bibitem{BH17}
H. Borges and M. Homma, \emph{Points on singular Frobenius nonclassical
curves}, Bull. Braz. Math. Soc. (N.S.) \textbf{48} (2017), 93--101.
\url{https://arxiv.org/pdf/1511.00339}.

\bibitem{H89}
A. Hefez, \emph{Non-reflexive curves}, Compositio Math.
\textbf{69} (1989), 3--35.
\url{https://www.numdam.org/item/CM_1989__69_1_3_0.pdf}.

\bibitem{HV90}
A. Hefez and J. F. Voloch, \emph{Frobenius non-classical curves},
Arch. Math. (Basel) \textbf{54} (1990), 263--273.
The Gauss-map consequence is restated as Theorem 1.1 in \cite{A21}.

\bibitem{K}
 E. Kunz, \emph{Residues and duality for projective algebraic varieties}, American Mathematical Society, 2008.
 
\bibitem{NU}
W. Niu and B. Ulrich, \emph{A note on Mather-Jacobian multiplier ideals},
arXiv:1404.5092 (2014), Theorem 1.3 and Section 3.
\url{https://arxiv.org/pdf/1404.5092}.

\bibitem{SV86}
K.-O. St\"ohr and J. F. Voloch, \emph{Weierstrass points and curves over
finite fields}, Proc. London Math. Soc. (3) \textbf{52} (1986), 1--19.
\url{https://doi.org/10.1112/plms/s3-52.1.1}.

\bibitem{V91}
J. F. Voloch, \emph{Complete arcs in Galois planes of non-square order},
in \emph{Advances in Finite Geometries and Designs}, Oxford University
Press, 1991, pp. 401--406.
\url{https://www.math.canterbury.ac.nz/~f.voloch/Pdfs/arcs_nonsq.pdf}.
\end{thebibliography}
\end{document}